\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Tridiagonal Nahm sums at orders 6r-7 and 6r-5}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Li}{\operatorname{Li}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{q}}
\newcommand{\gQ}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{Q}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\la}{\lambda}
\newcommand{\V}{\mathcal V}
\newcommand{\eps}{\varepsilon}

\title{Tridiagonal Nahm sums at orders $6r-7$ and $6r-5$}
\author{Cetin Hakimoglu-Brown}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study an equal-step Nahm sum of rank $r\ge3$ with a positive
rational parameter at one end of a tridiagonal matrix. The family is
the rank-one pencil through the two matrices whose inverses occur in
the work of Baek and Gang on supersymmetric minimal models. Exactly
two parameter values give a last coordinate determined by the cosine
of a rational multiple of $\pi$; the proof uses multiplicative
independence of two side ratios in a scalene triangle with rational
angles. At these two values the dilogarithm evaluations are instances
of Kirillov's identities, and the even parts of the inverse sums are
the characters of Baek and Gang. What is new is the treatment of the
unrestricted sums on both sides of matrix inversion. For each of the
four matrices we give $r+1$ rational shifts with theta evaluations,
and for $3\le r\le12$ an exact calculation proves that these shifts
exhaust the modular possibilities. No bound on shift denominators is
used.
\end{abstract}

\section{The two boundary values}
For a rational symmetric positive definite matrix $A$ of size $r$, write
\[
 F_{A,B,C}(q)=
 \sum_{n\in\Z_{\ge0}^r}\frac{q^{n^tAn/2+B^tn+C}}{\prod_{i=1}^r(q)_{n_i}},
 \qquad (q)_k=\prod_{j=1}^k(1-q^j).
\]
We use $q=e^{2\pi i\tau}$ with $\Im\tau>0$, and $\tau$ specifies
all fractional powers. All denominator steps are one. A shift $B\in\Q^r$
is called modular if some $C\in\Q$ makes this a modular function of
weight zero on a finite-index subgroup of $\mathrm{SL}_2(\Z)$,
meromorphic at the cusps. The positive point is defined by
\begin{equation}\label{saddle}
 1-x_i=\prod_j x_j^{A_{ij}},\qquad 0<x_i<1 .
\end{equation}
For existence and uniqueness see \cite[Lemma 2.1]{vz}.

Set $d=r-2\ge1$ and order the variables as $n=(a,b_1,\dots,b_d,c)^t$.
For $\rho\in\Q_{>0}$ define $A(\rho)$ by
\begin{equation}\label{forms}
 \tfrac12 n^t A(\rho)n=
 \frac{\rho}{8}(2a-b_1)^2
 +\frac14\sum_{i=1}^{d-1}(b_i-b_{i+1})^2
 +\frac{(b_d+c)^2+c^2}{2}.
\end{equation}
The squares involve independent linear forms, so $A(\rho)$ is positive definite. We write
\[
 A_-=A(1),\quad A_+=A(2),\qquad p_-=6r-7,\quad p_+=6r-5 .
\]
Here $p$ denotes the order in the sine formula. It need not be the
level of a congruence subgroup for $F_{A,B,C}$. The two matrices
$A_\pm$ are the inverses of the matrices of Baek and Gang recalled
below, which differ in a single diagonal entry. By \eqref{rankone}
the family $A(\rho)$ is the line through $A_-$ and $A_+$ in the
rank-one direction joining them, and Theorem~\ref{boundary} asks
which members of this line have a positive point of the same
trigonometric type as its two distinguished members.

\begin{thm}\label{boundary}
Let $x$ be the positive point of $A(\rho)$. For $0<\theta<\pi/2$ with $\theta/\pi\in\Q$ we have
$x_c=1-(2\cos\theta)^{-2}$ if and only if
\[
 (\rho,\theta)=(1,\pi/p_-)\quad\text{or}\quad(2,\pi/p_+).
\]
For $r\ge4$ these are also exactly the parameters for which
$(1-x_c)^{-1}$ is totally positive. The same conclusion holds for
$r=3$ in the range $0<\rho\le2$.
\end{thm}

\noindent Identify a vector $B$ with its linear form $B^tn$. Define
\begin{align*}
 \V_+&=\{0,a,a+b_d/2+c\}\ \cup\
        \{a-b_i/2:1\le i\le d\},\\
 \V_-&=\{0,-a/2+b_1/4,b_1/2,(b_1+b_d)/2+c\}\\
 &\hspace{3em}\cup\ \{(b_1-b_i)/2:2\le i\le d\}.
\end{align*}

\begin{thm}\label{classification}
For every $r\ge3$ and either sign, every shift in $\V_\pm$ is modular
for $A_\pm$, and every shift in $A_\pm^{-1}\V_\pm$ is modular for
$A_\pm^{-1}$. For $3\le r\le12$ these lists are complete over $\Q$.
\end{thm}

Theorem~\ref{boundary} concerns the parameter and uses only the
arithmetic of the positive point; total positivity means that every
conjugate of the number is positive real. Theorem~\ref{classification}
concerns the shifts and uses $q$-series together with one necessary
asymptotic equation. We do not know whether modularity forces the
angle condition. For $r=3$, the finiteness theorem of \cite{r3}
implies that only finitely many parameters $\rho$ carry a modular
shift: every $A(\rho)$ lies outside the exceptional set of that
paper, and distinct parameters have distinct positive points by
\eqref{edge} below. Whether $\rho=1,2$ are the only ones is open.
We conjecture that the shift lists are complete in every rank; the
exact test of Section~\ref{rational} proves this through rank
twelve, and the discussion at the end of that section explains what
a uniform proof would require.

\subsection*{Matrix entries}
For $A_+$ the diagonal is $(2,1,\ldots,1,3/2,2)$ with $r-3$ ones.
The superdiagonal, read from the top, is $(-1,-1/2,\ldots,-1/2,1)$
with $r-3$ entries equal to $-1/2$. Write $v=e_1-e_2/2$. Then
\begin{equation}\label{rankone}
 A_-=A_+-vv^t,\qquad A_-^{-1}=A_+^{-1}+e_1e_1^t/2 .
\end{equation}
The first assertion follows from \eqref{forms}, the second by multiplying
and using $A_+e_1=2v$. The entries of $G=A_+^{-1}$ are
\[
 G_{11}=(r-1)/2,\quad G_{1r}=-1/2,\quad G_{rr}=1,\qquad
 G_{1j}=r-j,\quad G_{jr}=-1,\quad G_{ij}=2(r-\max(i,j))
\]
for $2\le i,j<r$, with the rest given by symmetry.
For instance, at orders eleven and thirteen the matrices are respectively
\[
 A_-=\begin{pmatrix}1&-1/2&0\\-1/2&5/4&1\\0&1&2\end{pmatrix},
 \qquad
 A_+=\begin{pmatrix}2&-1&0\\-1&3/2&1\\0&1&2\end{pmatrix}.
\]

\subsection*{Relation to earlier work}
Baek and Gang \cite[Sections 2.3--2.4]{bg} studied both progressions
in their work on the supersymmetric minimal models $SM(3,p)$.
If $J_r$ reverses the coordinate order and
$D=\diag(1,\ldots,1,2)$, their two matrices are exactly
\begin{equation}\label{bgmat}
 K_\pm=D J_r A_\pm^{-1}J_r D .
\end{equation}
In particular the change in a single diagonal entry was already
observed there. The last denominator in their sums is $(q)_{2m_r}$.
The change of variables $n=J_r Dm$ therefore gives the part with $a$
even. Section~\ref{characters} identifies the associated shift and both
parity contributions. Baek and Kang \cite[Sections 2.4.2--2.4.3]{bk}
return to the same models.

There are earlier formulas for closely related sums. Deleting the
variable $c$ from the inverse forms recovers the sums of Feigin, Foda
and Welsh \cite[Theorems 2.1 and 2.3]{fw}, as explained below.
The order-eleven mixed-step pair of Mizuno \cite[(54)]{miz} and
Wang and Wang \cite[Theorem 1.6]{ww} has steps $(1,1,2)$ and
$(2,2,1)$. The families of Du, Ji, Shen and Xu \cite[Theorems
1.1--1.3]{du} also have $r+1$ specified shifts and use unequal steps.
In the equal-step setting, reversing the variables and putting
$Q=q^4$ in \cite[(1.30)]{shi} gives the order-eleven quadratic
form above with the extra term $b_1^2/8$ in the exponent of $Q$.
The trigonometric identities in our calculation are instances of
Kirillov's general identity \cite[Theorem 7]{kir}.

Our questions concern the unrestricted ordinary sums on both sides
of matrix inversion, the exclusion of further rational shifts, and
the selection of the two boundary parameters within \eqref{forms}.
The series identities are proved in full so that the distinction
between a parity restriction and the full sum can be checked directly.

\subsection*{Two tests for familiar constructions}
There is a direct way to distinguish the four ordinary matrices from
two standard ways of increasing rank. In this paragraph a comparison
allows simultaneous permutation of the rows and columns.

\begin{prop}
None of $A_\pm,A_\pm^{-1}$ is an output of the rank multiplication
in \cite[Theorem 4.2]{vz} with multiplier greater than one, or of
one elementary two-index lift as in \cite[(1.7)]{cao} and
\cite[(1.8)--(1.10)]{cao2}, with or without subsequent inversion.
\end{prop}
\begin{proof}
For the first construction the output $Y$ has $Y-I$ with repeated
rows, by the formula $Y-I=E_m\otimes(A-I)$ with every entry of
$E_m$ equal to $1/m$. For $A_\pm-I$ the rows are distinct. Adjacent
rows differ at an outside neighbor. Nonadjacent rows could agree
only for the two endpoints of a path of length two, where the
off-diagonal signs differ. The same test works for the inverse
since $A^{-1}-I=-(A-I)A^{-1}$.

For the lift the old indices $i,j$ and new index $k$ satisfy
$Y(e_i+e_j-e_k)=e_i+e_j$ by the column formula for $Y$.
Thus one of our four matrices $X$ would have to satisfy
\[
 X(e_i+e_j)=e_i+e_j-e_k,\qquad
 X_{ii}=X_{jj}=1-X_{ij}.
\]
In the inverse matrices the middle diagonal entries are distinct
even integers. Equal diagonal entries must involve index 1. Pairing
it with a middle index gives positive $X_{ij}$ and both diagonal
entries at least one. Pairing it with the last index gives
$X_{ij}=-1/2$ and $X_{jj}=1$. Neither works.
In the tridiagonal matrices no adjacent pair satisfies the diagonal
condition, and a nonadjacent pair must have both diagonals equal to
one. Such a pair has at least two outside neighbors. Its right-hand
index has a neighbor to its right, and there is a vertex between the
two indices. At a shared neighbor the entries have the same negative
sign. Thus at least two outside coordinates are nonzero, a contradiction.
\end{proof}
These tests concern the specified matrix operations only; other
identities between the resulting functions are not excluded.

\section{A lemma on rational angles}
The following argument uses only three cyclotomic differences. For
a related problem comparing products at two roots of unity, and a
general criterion for relations, see Dvornicich \cite{dvor}.

\begin{lem}\label{triangle}
If a scalene triangle has all angles in $\pi\Q$ and side lengths
$A,B,C$, then $A/C$ and $B/C$ are multiplicatively independent.
\end{lem}
\begin{proof}
Write the angles as integral multiples of $\pi/N$ with the smallest
possible $N$. A relation among the ratios yields a relation on three
distinct lengths whose exponents sum to zero. No exponent can vanish.
Consequently one side is a weighted geometric mean of the other two
with rational weights strictly between zero and one. By the sine rule,
putting $s_j=|\sin(\pi j/N)|$, we would have
\begin{equation}\label{mean}
 s_m=s_n^\lambda s_{n+m}^{1-\lambda},
 \qquad 0<\lambda<1,\quad \lambda\in\Q,\quad (m,n,N)=1.
\end{equation}
Indeed the third angle is $(N-m-n)\pi/N$. Clearing powers and squaring
expresses the relation using $4s_j^2=(1-\zeta_N^j)(1-\zeta_N^{-j})$.
Thus \eqref{mean} remains true after multiplying all indices by any
unit modulo $N$. The three values remain distinct, since an equality
of squared values can be taken back by the inverse automorphism.

Let $h=(m,N)$, $q=N/h$ and $\alpha=\pi/q$. There are
$L=\varphi(N)/\varphi(q)$ units $k$ with $km\equiv h\bmod N$,
by surjectivity of reduction of units. They give distinct residues
$b=kn\bmod N$ since $(m,n,N)=1$. Take $0<b<N$ and write
$y=\pi b/N$. We have $q\ge3$, since $q=2$ would make the mean
maximal. If $\pi-\alpha<y<\pi$, both other sines are smaller than
$\sin\alpha$, which is impossible. Endpoints giving zero are excluded.
On $0<y<\pi-\alpha$ the function
\[
 \lambda\log\sin y+(1-\lambda)\log\sin(y+\alpha)
\]
is strictly concave, so it takes the prescribed value at most twice.
Hence $L\le2$. As $\varphi(h)\le L$, this leaves
$h=1,2,3,4,6$. For $h=1$ the mean is the smallest nonzero sine,
which is impossible.

Suppose $L=2$. The two arguments lie on opposite sides of the
midpoint $(\pi-\alpha)/2$, where both sines equal
$\cos(\alpha/2)\ge\sin\alpha$. For $q=3$ the midpoint already gives equality with
coincident sines, leaving at most one admissible solution. For $q>3$
one solution must lie in $(0,\alpha)$ and the other in
$(\pi-2\alpha,\pi-\alpha)$, since in the intervening closed interval
both sines are at least $\sin\alpha$. The separation is greater than
$\pi-3\alpha$ and at most $(1-1/h)\pi$, since the two multipliers
are congruent modulo $q$. Thus $q<3h$.

We record a norm obstruction. If $(h,q)=1$, $h>1$ and $q$ is a
power of a prime $\ell$, then $1-\zeta_N^m$ has norm a positive
power of $\ell$. The other indices are prime to $h$, so the two
other roots of unity have orders divisible by $h$. Neither of their
differences from one has norm divisible by $\ell$. This contradicts
\eqref{mean} after clearing powers. Here we used
$\Phi_j(1)=\ell$ for $j$ a positive power of $\ell$ and $\Phi_j(1)=1$
for $j>1$ with at least two prime divisors.

For $h=3,4,6$ the inequality $L\le2$ gives $L=2$ and $(h,q)=1$
by Euler's product for $\varphi$. Every $q$ with $3\le q<3h$
coprime to the corresponding $h$ is a prime power. This leaves $h=2$.
If $q$ is even, $L=2$ and $q<6$, so $N=8$. The two lifts then
interchange $s_1$ and $s_3$, forcing equal weights, whereas
$s_2^2=1/2\ne\sqrt2/4=s_1s_3$.
If $q$ is odd and $q<11$, the norm obstruction applies.
For $q\ge11$ odd the two other indices after mapping $m$ to $2$
must give $s_1,s_3$, since one sine is strictly smaller than $s_2$
and the indices differ by $2$ without wrapping around $N$.
Multiplying by the unit $q-2$ takes $s_2$ to $\sin(2\pi/q)$
and the other values to $\cos(\pi/q)$ and $\cos(3\pi/q)$, both
larger. This last contradiction proves the lemma.
\end{proof}

For prime $N$ the conclusion also follows from independence of
logarithms of cyclotomic numbers \cite[Theorem 1.4]{pathak}. The
three-index argument above permits composite $N$ and indices sharing
factors with $N$. In principle the lemma could be reduced to the
description of all multiplicative relations among the numbers
$1-\zeta_N^j$ by Bass \cite{bass} and Ennola \cite{enn}, since
$2s_j=|1-\zeta_N^j|$. However, for composite $N$ these relations
are not all consequences of the distribution and conjugation
relations: Ennola found an exceptional relation at $N=105$, and
Conrad \cite{conrad} describes the general phenomenon. A reduction
would have to handle such relations with three-term support, and
we have not found it shorter than the direct argument. Since the
ratios are algebraic, Gelfond--Schneider also shows that the
quotient of their logarithms is transcendental.

\section{Recovering the boundary parameter}
Put $z=(1-x_c)^{-1/2}$ and let $S_0=0$, $S_1=1$,
$S_{j+1}(z)=zS_j(z)-S_{j-1}(z)$. For $z=2\cos\theta$ these are
$\sin(j\theta)/\sin\theta$. We use the indices
\[
 u=2d+1,\qquad v=2d+3,\qquad w=u+v=4d+4 .
\]
For $1\le i\le d$ let $D_i=x_{b_i}^{-1/2}$. Complete the sequence
by $D_{d+1}=1/z$ and $D_0=D_1/\sqrt{1-x_a}$. The last equation
of \eqref{saddle} gives $D_d=z-z^{-1}$, while the first gives
$1-x_a=(x_aD_1)^\rho$. The $b_i$ equations now give
\[
 D_i^2-1=D_{i-1}D_{i+1}\quad(1\le i\le d).
\]
Indeed, the left boundary contributes the factor
$(x_aD_1)^{-\rho/2}=(1-x_a)^{-1/2}$ multiplying $D_1$,
and the right boundary contributes $x_c/D_d=1/z$.
Both replacements apply when $d=1$. Backwards recursion yields
\begin{equation}\label{rec}
 D_i=S_{v-2i}(z)/z,\qquad
 \sqrt{1-x_a}=\frac{S_u}{S_v},\qquad
 x_a=\frac{z S_w}{S_v^2}.
\end{equation}
Here $S_j^2-S_{j-2}S_{j+2}=z^2$ and $S_v^2-S_u^2=zS_w$
are polynomial identities from sine addition. In particular
$S_u,S_v,S_w>0$ at the positive point. Substitution into the
first equation gives
\begin{equation}\label{edge}
 \frac{S_w}{S_v}=\left(\frac{S_u}{S_v}\right)^\alpha,
 \qquad \alpha=\frac2\rho-1>-1 .
\end{equation}

\begin{proof}[Proof of the rational-angle assertion of Theorem~\ref{boundary}]
Suppose $z=2\cos\theta$ with $\theta/\pi$ rational and
$0<\theta<\pi/2$. By \eqref{rec}, the sines at all the odd
multiples from $\theta$ to $v\theta$ are positive. The step is
$2\theta<\pi$, so $v\theta<\pi$. Since $S_v>S_u$, the sine
difference formula gives $(v-1)\theta<\pi/2$, hence $w\theta<\pi$.
The three angles
\[
 u\theta,\quad v\theta,\quad \pi-w\theta
\]
form a triangle. Its first two sides are distinct. Equation
\eqref{edge} and Lemma~\ref{triangle} force two sides to coincide.
When $S_w=S_u$ we obtain $(w+u)\theta=\pi$ and $\alpha=1$,
hence $\rho=1$. When $S_w=S_v$ we get $(w+v)\theta=\pi$ and
$\alpha=0$, hence $\rho=2$. Conversely these choices give exactly
the positive points in Theorem~\ref{main} below.
\end{proof}

\begin{proof}[Proof of the total positivity assertion]
Write $\alpha=M/N$ in lowest terms with $N>0$. The equation
$S_w^N=S_u^M S_v^{N-M}$, after moving negative powers to the
opposite side, is a monic polynomial equation for $z$. In fact
$S_j$ is monic of degree $j-1$ for $j\ge1$, and the difference of
degrees between left and right is $Nu+2M>N(u-2)>0$.
Thus $z$ is an algebraic integer.

Suppose $z^2$ is totally positive. All conjugates of $z$ are real.
If one has absolute value $Z\ge2$, taking absolute values in the
polynomial equation gives \eqref{edge} at $Z$, by parity of the
$S_j$. The sequence $S_j(Z)$ is positive and increasing for $j\ge1$.
This is impossible when $\alpha\ge0$. For $d\ge2$ we also have
$wu>v^2$ and
\[
 \frac{S_w(Z)S_u(Z)}{S_v(Z)^2}\ge\frac{wu}{v^2}>1 .
\]
Indeed put $Z=2\cosh t$ and use $S_j=\sinh(jt)/\sinh t$ with
the limiting values at $t=0$. The function
$\log(\sinh(xt)/(xt))$ is increasing and convex for $x>0$ when
$t>0$, by differentiation, and $(w+u)/2>v$.
This contradicts \eqref{edge} since $1+\alpha>0$ and $S_u<S_v$.

Every conjugate of $z$ therefore belongs to $(-2,2)$ in the stated
ranges. A root of $T^2-zT+1$ is an algebraic integer with all conjugates
on the unit circle. Kronecker's theorem makes it a root of unity, giving
the rational-angle case. Conversely the specified cosine values have
nonzero real conjugates, so their squares are totally positive.
\end{proof}

\section{The positive points and their dilogarithms}
Use the unshifted Rogers dilogarithm
\[
 L(x)=\Li_2(x)+\tfrac12\log x\log(1-x),\qquad
 L(1)=\pi^2/6,\qquad L(x)+L(1-x)=L(1).
\]
The growth exponent of the ordinary sum is $\sum_i L(1-x_i)$ by
\cite[Theorem 2.3]{vz}. The inverse point is $\mathbf1-x$.
For either choice of sign, let $p=p_\pm$, $\theta=\pi/p$ and
$s_j=\sin(j\theta)$. Put
\[
 D_i=\frac{s_{2d+3-2i}}{s_2}\quad(0\le i\le d+1),\qquad
 t=(s_1/s_2)^2,\qquad x_a^+=1/D_0,\quad x_a^-=\frac1{1+D_1}.
\]
\begin{thm}\label{main}
The positive point of $A_\pm$ is
\[
 x=(x_a^\pm,D_1^{-2},\ldots,D_d^{-2},1-t).
\]
Its field is $\Q(\zeta_p+\zeta_p^{-1})$ and
\begin{align}
 L(x_a^\pm)+\sum_{j=1}^d L\left(\frac{s_2^2}{s_{2j+1}^2}\right)+L(1-t)
 &=\left(2-\frac4p\right)L(1),\label{sum}\\
 \sum_i L(1-x_i)&=\left(d+\frac4p\right)L(1).\label{comp}
\end{align}
\end{thm}

\begin{proof}[Verification of the point]
The sine addition laws give
\[
 D_i^2-1=D_{i-1}D_{i+1},\qquad
 D_dD_{d+1}=1-t,\qquad
 D_0^2-D_1^2=\frac{s_{4d+4}}{s_2}
 =\begin{cases}D_0 &(+),\\D_1 &(-).\end{cases}
\]
In particular $x_a^-=D_1/D_0^2$. The first equation of \eqref{saddle}
reads $1-x_a=x_a^2 D_1^2$ in the plus case and $1-x_a=x_a D_1$
in the minus case. In the $b_i$ equations both sides equal
$D_{i-1}D_{i+1}/D_i^2$. At the first edge this uses
$(x_a^+)^{-1}=D_0$ or $(x_a^-)^{-1/2}D_1^{1/2}=D_0$.
At the last edge the factor $1-t=D_dD_{d+1}$ gives the same rule,
including when $d=1$. The final equation is
$t=D_d^{-2}(1-t)^2$. All entries lie in $(0,1)$. Uniqueness follows
from strict negative definiteness of the Jacobian of
$\log(1-x)-A_\pm\log x$ in logarithmic coordinates.

All sine ratios belong to the indicated field since $p$ is odd, by
the sine recurrence and $2\cos(\pi/p)\in\Q(\zeta_p)^+$. Conversely
$t^{-1}=2+\zeta_p+\zeta_p^{-1}$ already generates this field.
\end{proof}

\subsection*{A direct proof of the dilogarithm formulas}
The values follow from Kirillov, as detailed below. We first give a
telescoping verification independent of modularity. For
$0<\alpha<\beta<\pi$ let
\[
 z=\frac{\sin\alpha}{\sin\beta}e^{i(\beta-\alpha)},\qquad
 1-z=\frac{\sin(\beta-\alpha)}{\sin\beta}e^{-i\alpha},\qquad
 F(\alpha,\beta)=2\Re\left(\Li_2(z)+\tfrac12\log z\log(1-z)\right),
\]
with principal branches. Put $u=\log|z|$ and $v=\log|1-z|$.
Differentiation gives
\[
 dF=u\,dv-v\,du+\beta\,d\alpha-\alpha\,d\beta .
\]
When $\beta+\alpha<\pi$ we claim
\begin{equation}\label{tele}
 F(\alpha,\beta)-F(\alpha,\beta+\alpha)
 =L\left(\frac{\sin^2\alpha}{\sin^2\beta}\right).
\end{equation}
Indeed denote the logarithms at $(\alpha,\beta+\alpha)$ by $u',v'$.
Then $u'=u+v'$ and $v-v'=\log(1-e^{2u})$. The angular terms cancel,
so the differential of the difference is
$u\,d(v-v')-(v-v')\,du=dL(e^{2u})$. Letting $\alpha\to0$ with
$\beta$ fixed gives zero for the integration constant.

Set $\alpha=2\theta$. At $\beta=3\theta$,
\[
 u=\tfrac12\log t-\log(1-t),\qquad v=\log t-\log(1-t).
\]
Thus $dF=dL(t)$ along this curve and
\[
 F(2\theta,3\theta)=L(t)+L(1).
\]
Indeed as $\theta\to0$ the constant is $2L(2/3)-L(1/4)=L(1)$,
by the Rogers five-term relation at $(1/2,1/2)$, equivalently
$2L(1/2)=L(1/4)+2L(1/3)$.

At the other endpoint take respectively
\[
 \beta_+=(\pi+\alpha)/3,\qquad \beta_-=(\pi+2\alpha)/3 .
\]
Along the first curve put $x=\sin\alpha/\sin\beta_+=1-4\cos^2\beta_+$.
Along the second put $x=\sin\alpha/(\sin\alpha+\sin(\beta_--\alpha))$.
The two pairs of logarithms are
\[
 (u,v)=
 \begin{cases}
 (\log x,\tfrac12\log(1-x)) &(+),\\
 (\log x-\tfrac12\log(1-x),\tfrac12\log(1-x)) &(-).
 \end{cases}
\]
For the minus formula use $\sin\beta_-=2\sin(\beta_--\alpha)
\cos(\beta_--\alpha)$ and
$\sin^2\beta_-=\sin(\beta_--\alpha)
(\sin(\beta_--\alpha)+\sin\alpha)$. Thus in both cases
$dF=dL(x)+(\pi/3)d\alpha$. Both $F$ and $L(x)$ tend to zero as
$\alpha\to0$. At $\theta=\pi/p_\pm$ we have
$\beta_\pm=(2d+3)\theta$ and $x=x_a^\pm$, so
\[
 F(2\theta,(2d+3)\theta)=L(x_a^\pm)+2\pi\theta/3 .
\]
Summing \eqref{tele} with $\beta=3\theta,5\theta,\ldots,(2d+1)\theta$
and adding the two endpoint terms proves \eqref{sum}.
Reflection gives \eqref{comp}.\hfill$\square$

\subsection*{Kirillov's continued fractions}
For clarity we identify the precise specialization of \cite[Section
1.5, (1.35)--(1.38)]{kir}. Use $k=1$, $l=0$ and denote Kirillov's
rational parameter by $P$. In conventional continued-fraction order
the two choices are
\[
 P_-=[1;d,2]=\frac{2d+3}{2d+1},\qquad
 P_+=[0;1,d,2]=\frac{2d+1}{2d+3}.
\]
Kirillov lists the partial quotients in reverse. His continuants
starting at $y_0$ are $1,2,2d+1,2d+3$ and $1,2,2d+1,2d+3,2d+1$
respectively. With $R=2,3$ the denominator $y_{R+1}+2y_R$ gives
$p_-,p_+$. Writing $\sigma=(-1)^R$, the left side in his formula is
\[
 L(t)-\sum_{j=1}^d L\left(\frac{s_2^2}{s_{2j+1}^2}\right)
 +L\left(\frac{s_{2d+1}^2}{s_{2d+3}^2}\right)+\sigma L(1).
\]
The penultimate argument is $1-x_a$ by \eqref{rec}, and the right
side is $\sigma\,3P L(1)/(P+2)=(\sigma+4/p)L(1)$.
Reflection gives \eqref{sum}. Thus the evaluations follow from
Kirillov, and the direct argument above verifies them in the present
variables. Related formulas with the same endpoint terms occur in
Bytsko \cite[(4.24)--(4.25)]{by}.

\section{Theta evaluations for the signed matrices}
Write $(x)_n=\prod_{j=0}^{n-1}(1-xq^j)$, $J=(q)_\infty$
and $\eta(\tau)=q^{1/24}J$. For a linear form $B$ let
\[
 S_\pm(B)=\sum_{a,b_1,\ldots,b_d,c\ge0}
 \frac{q^{n^tA_\pm n/2+B(n)}}{(q)_a(q)_c\prod_{i=1}^d(q)_{b_i}}.
\]
The table gives $d+3=r+1$ shifts for each matrix. Each shift is
written as a linear form, so $a$ denotes the first coordinate vector.
The exclusion of additional shifts through rank twelve is proved in Section~\ref{rational}.
\begin{equation}\label{shifts}
\begin{array}{c|cc}
 & B_+ & B_-\\\midrule
 \text{first} &0&-a/2+b_1/4\\
 \text{second}&a& b_1/2\\
 1\le k\le d&a-b_k/2&(b_1-b_k)/2\\
 \text{last}&a+b_d/2+c&(b_1+b_d)/2+c
\end{array}
\end{equation}
The zero shift for $A_-$ is the case $k=1$.

\begin{thm}\label{signedthm}
For each row of \eqref{shifts} there is a rational $C$ given below
for which $q^C S_\pm(B_\pm)$ is a modular function of weight zero on a
finite-index subgroup of $\mathrm{SL}_2(\Z)$, meromorphic at its cusps.
For the zero shift, $C=-(d+4/p_\pm)/24$.
\end{thm}

\subsection*{The common summation step}
Set $R(j)=\sum_{a\ge0}q^{a^2+ja}/(q)_a$. For a rapidly decreasing
sequence $U$ indexed by the integers, put
\[
 \mathcal B_b(U)=\sum_{m+n=b}\frac{U(n-m)}{(q)_m(q)_n},\qquad
 (\mathcal K U)(K)=\sum_{L\in\Z}q^{(L-K)^2/4}U(L),
\]
where $m,n\ge0$. We will use the two identities
\begin{align}
 \frac1{(q)_b}\sum_{j\ge0}q^{(j-b)^2/4}\mathcal B_j(U)
 &=J^{-1}\mathcal B_b(\mathcal K U),\label{transfer}\\
 \sum_{b\ge0}q^{b^2/2}R(b)\mathcal B_b(U)
 &=J^{-1}\sum_{L\in\Z}q^{L^2/2}U(L).\label{closure}
\end{align}
To prove \eqref{transfer} compare coefficients of $U(L)$ and remove
the factor $q^{(L-b)^2/4}/(q)_b$. It suffices that
\[
 f_b(L):=\sum_{m\ge\max(0,-L)}
 \frac{q^{m(m+L-b)}}{(q)_m(q)_{m+L}}
 =\frac1J\sum_{m=0}^b\gb bm q^{m(m+L-b)},
\]
where $\gb bm=(q)_b/((q)_m(q)_{b-m})$, zero outside the usual range.
At $b=0$ this is the Durfee rectangle identity
$\sum_{v-u=L}q^{uv}/((q)_u(q)_v)=1/J$. For $L\ge0$ it follows
by removing the largest $u$ by $u+L$ rectangle in a partition, and
for $L<0$ by interchanging $u,v$. Both sides obey
$f_b(L)=f_{b-1}(L)+q^{1+L-b}f_{b-1}(L+1)$, by cancellation on the left
and Gaussian Pascal on the right.

For \eqref{closure}, the desired coefficient identity is
\[
 \sum_{n-m=L}\frac{q^{2mn}R(m+n)}{(q)_m(q)_n}=\frac1J .
\]
Expand $R$ with index $j$ and put $u=m+j$, $v=n+j$. The exponent
becomes $uv+mn$. For fixed $u,v$ one has
\[
 \sum_{j=0}^{\min(u,v)}
 \frac{q^{(u-j)(v-j)}}{(q)_{u-j}(q)_{v-j}(q)_j}
 =\frac1{(q)_u(q)_v}.
\]
Indeed, denoting the summand by $t_{u,v,j}$ and extending it by zero,
sum $(1-q^u)t_{u,v,j}=q^{v-j}t_{u-1,v,j}
 +(1-q^{v-j+1})t_{u-1,v,j-1}$ and induct on $u$.
Now apply the Durfee identity again.

\subsection*{How the shifts enter}
The reflection condition $U(-2-L)=-U(L)$ is preserved by $\mathcal K$.
Whenever it holds,
\begin{align}
 q^{-b/2}\mathcal B_b(U)&=\mathcal B_b(q^{-L/2}U),\label{move}\\
 \sum_{b\ge0} q^{b^2/2+b/2}R(b+1)\mathcal B_b(U)
 &=J^{-1}\sum_{L\in\Z}q^{L^2/2+L/2}U(L).\label{lastmove}
\end{align}
In \eqref{move} the difference contains $1-q^m$. Cancel this factor,
reduce $m$ by one and interchange the two remaining indices to obtain
cancellation by reflection. For \eqref{lastmove} increase $n$ by one.
Writing $b'=m+n'$ and $L'=n'-m$, the additional weight relative to
$q^{b'^2/2}R(b')$ becomes
\[
 q^{-b'/2}(1-q^{n'})U(L'-1).
\]
The first term cancels under $m\leftrightarrow n'$. The second becomes
$q^{-L'/2}U(L'-1)$ after this interchange. Now use \eqref{closure}
and put $L=L'-1$.

\subsection*{The first edge for the plus sign}
Define
\[
 T_j=\frac1J\sum_{h\in\Z}(-1)^h q^{(5h^2+(2j+1)h)/2},\qquad
 U_j(L)=q^{L^2/4}T_{j-L}.
\]
For $j=0,1$ we have
\begin{equation}\label{firstplus}
 \frac{q^{b^2/4}R(j-b)}{(q)_b}=\mathcal B_b(U_j).
\end{equation}
The two Rogers--Ramanujan identities and Jacobi's triple product give
$R(0)=T_0$, $R(1)=T_1$.
Set $Q=q^{-1}$ and
$f_n(j,w)=\sum_{m=0}^n\gQ nm Q^{-wm}T_{j-n+2m}$.
The identities $T_{-1-j}=T_j$ and $T_{j+5}=-Q^{j+3}T_j$ follow by
reindexing. Gaussian Pascal gives
\begin{align*}
 f_{n+1}(j,w)&=f_n(j-1,w)+Q^{n-w} f_n(j+1,w+1)\\
 &=f_n(j-1,w-1)+Q^{-w} f_n(j+1,w).
\end{align*}
Reversing $m$ gives $f_n(-1,0)=f_n(0,0)$ and
$f_n(4-j,w)=-Q^{2-j+(1-w)n} f_n(j,2-w)$. In particular
$f_n(2,1)=0$. With $X_n=f_n(0,0)$ this yields
$f_{n+1}(1,0)=f_{n+1}(1,1)=X_n$ and
$X_{n+1}=X_n+Q^nf_n(1,1)$. Comparing with
$R(j)-R(j+1)=q^{j+1}R(j+2)$ proves $f_n(j,0)=R(j-n)$ for $j=0,1$.
Use $\gQ bm=q^{-m(b-m)}\gb bm$ to obtain \eqref{firstplus}.
The same reindexing of $T$ gives $U_1(-2-L)=-U_1(L)$.

\subsection*{The first edge for the minus sign}
For $L=2k+e$ with $e=0,1$, set
\[
 \xi(L)=
 \begin{cases}(-1)^{k(k-1)/2}& e=0\text{ or }k\text{ even},\\
 0&\text{otherwise},\end{cases}\qquad
 U(L)=\xi(L)q^{(3L^2-2L+e)/16}(-q^{(1-e)/2})_\infty .
\]
We claim
\begin{equation}\label{firstminus}
 (q)_b\mathcal B_b(U)=E_b:=q^{b^2/8}(-q^{(1-b)/2})_\infty .
\end{equation}
Euler summation identifies the right side with the sum over $a$
of $q^{(2a-b)^2/8}/(q)_a$. The two elementary symmetries
\[
 U(-2-L)=-q^{L+1}U(L),\qquad
 U(L+2)=q^{(L+1)/2}U(-L)
\]
follow by checking parities. Write $S_b=(q)_b\mathcal B_b(U)$.
Applying $\gb{b+1}m=\gb bm+q^{b+1-m}\gb b{m-1}$ gives
\[
 S_{b+1}=\sum_{m+n=b}\gb bm\big(U(L+1)+q^nU(L-1)\big)
 =\sum_{m+n=b}\gb bm U(L+1),\quad L=n-m,
\]
by cancellation of the second term under interchange of $m,n$.
Applying the other Pascal formula to this last expression gives
\[
 S_{b+2}=\sum_{m+n=b}\gb bm\big(U(L)+q^mU(L+2)\big)
 =(1+q^{(b+1)/2})S_b .
\]
The products $E_b$ obey this recurrence, with $E_0=U(0)$ and
$E_1=U(1)$. This proves \eqref{firstminus}.

For the first minus shift, the shifted sum over $a$ equals
$q^{-1/8}E_{b+1}$, so replace $U(L)$ by $q^{-1/8}U(L+1)$.
For the second, $U_*(L)=q^{L/2}U(L)$ satisfies $U_*(-2-L)=-U_*(L)$.
Applying \eqref{move} to $U_*$ gives
$\mathcal B_b(U_*)=q^{b/2}\mathcal B_b(U)$.

\subsection*{The resulting theta series and the constants}
For $L=(L_1,\ldots,L_d)\in\Z^d$ put
\[
 W(L)=\tfrac14\sum_{i=1}^{d-1}(L_i-L_{i+1})^2+L_d^2/2 .
\]
For the first row of \eqref{shifts} take $(V_+,V_-)=(U_0,q^{-1/8}U(\,\cdot+1))$.
For all other rows take $(V_+,V_-)=(U_1,U_*)$. Define $v\in\Q^d$ to be
zero in the first two rows, $-e_k/2$ in row $k$ of the indexed group,
and $e_d/2$ in the last row. Then
\begin{equation}\label{signedtheta}
 J^d S_\pm(B_\pm)=\sum_{L\in\Z^d}q^{W(L)+v^t L} V_\pm(L_1).
\end{equation}
Indeed sum over $a$, apply \eqref{transfer} successively through
$b_2,\ldots,b_d$ and close by \eqref{closure}. In row $k$, use
\eqref{move} just before leaving the $k$th variable. In the last
row use \eqref{lastmove} instead of \eqref{closure}. All sums converge
absolutely. In particular $U_j(L)$ has Gaussian decay since completing
the square in $h$ costs only $L^2/10+O(|L|+1)$ in its exponent.
The intervening kernels are Gaussian in consecutive differences
and the reciprocal factorials are uniformly bounded for each fixed $q$.

For the plus case define the positive definite matrix $M$ by
\[
 \tfrac12 (h,L)^t M(h,L)=W(L)+L_1^2/4+5h^2/2-hL_1.
\]
Its positivity follows by completing the square in $h$. Set
$\ell=(j+1/2,v)$ with $j=0$ in the first row and $1$ otherwise. Then
\[
 C_+=\tfrac12\ell^tM^{-1}\ell-(d+1)/24 .
\]
Indeed $\eta^{d+1}q^{C_+} S_+(B_+)$ is the theta series for $M$
translated by $M^{-1}\ell$, with character $(-1)^h$.

For the minus case let $\tfrac12 L^tNL=W(L)+3L_1^2/16$.
In the first row put $\ell=e_1/4$, $\gamma=-1/16$. In every other
row put $\ell=3e_1/8+v$, $\gamma=0$. Then
\[
 C_-=\tfrac12\ell^tN^{-1}\ell-\gamma-d/24-1/48 .
\]
To see this, split $L_1$ modulo eight. The parity factors in the
definition of $U$ are
\[
 q^{e/16}(-q^{(1-e)/2})_\infty=q^{1/48}
 \begin{cases}
 \eta(\tau)^2/\big(\eta(2\tau)\eta(\tau/2)\big),&e=0,\\
 2\eta(2\tau)/\eta(\tau),&e=1 .
 \end{cases}
\]
For the first row use the parity of $L_1+1$. The remaining exponent
is $\tfrac12 L^tNL+\ell^tL+\gamma$. Completing the square proves
the assertion. For zero shifts the simplifications of $C_\pm$ follow
from $(M^{-1})_{00}=(2d+1)/p_+$ and $(N^{-1})_{11}=8(2d-1)/p_-$,
by the tridiagonal determinant recursion.

In both cases translations and residue classes are rational. A rational
orthogonal basis for a positive definite rational quadratic form,
scaled to an integral sublattice of finite index, reduces each such
theta series to a finite sum of products of unary theta series on
rational cosets. Their classical transformation laws and those of
$\eta$ give weight zero on a common finite-index subgroup after
division, passing to the kernel of the finite multipliers. The theta
series and eta factors have Fourier expansions at every cusp and
$\eta$ is nonvanishing on the upper half-plane. This proves
Theorem~\ref{signedthm}.\hfill$\square$
\section{The inverse family}

Set $A=A_+$ and $p=p_+$. We give a direct evaluation for each listed inverse sum. Write
$T_i=a/2+b_1+\cdots+b_i$ for $0\le i\le d$, with $T_0=a/2$, and set
\[
 Q^\vee=\sum_{i=0}^d T_i^2+\tfrac12 c^2-cT_d.
\]
This is the quadratic form with matrix $A^{-1}$, including the factor
of $1/2$, as one checks by multiplying its Hessian by $A$. Let $0\le k\le d+1$ and $\delta\in\{0,1\}$, requiring
$k=d+1$ if $\delta=1$. Define
\[
 B^\vee_{k,\delta}\cdot(a,b_1,\ldots,b_d,c)
 =\sum_{i=0}^{k-1}T_i-\delta c/2 .
\]
The empty sum is zero. These vectors are precisely the images of the
signed shifts under $A^{-1}$. Indeed, writing $e_u$ for a coordinate
vector, differentiation of $Q^\vee$ gives
\[
\begin{array}{c|c}
 (k,\delta)&A B^\vee_{k,\delta}\\ \hline
 (0,0)&0\\
 (k,0),\quad 1\le k\le d & e_a-e_{b_k}/2\\
 (d+1,0)&e_a+e_{b_d}/2+e_c\\
 (d+1,1)&e_a
\end{array}
\]
For example $\partial_a Q^\vee=\sum_iT_i-c/2$ and
$\partial_{b_k}Q^\vee=2\sum_{i\ge k}T_i-c$, giving the second row.

Let $\chi$ be the nontrivial character modulo three, extended by zero
on multiples of three. For $e=0,1$ put
\[
 L_e=pe+6k-2-3\delta,\qquad H_e=e+\delta,\qquad
 C^\vee=\frac{L_0^2}{24p}+\frac{H_0^2}{8}-\frac1{12}.
\]
\begin{thm}\label{invtheta}
For all these shifts, the series
\[
 F^\vee=q^{C^\vee}\sum_{a,b_1,\ldots,b_d,c\ge0}
  \frac{q^{Q^\vee+\sum_{i<k}T_i-\delta c/2}}
       {(q)_a(q)_c\prod_{j=1}^d(q)_{b_j}}
\]
satisfies the theta identity
\begin{equation}\label{invthetaeq}
 \eta(\tau)^2 F^\vee=
 \sum_{e=0}^1\sum_{m,v\in\Z}
 \chi(1-(-1)^e m)\,
 q^{(2pm+L_e)^2/(24p)+(2v+H_e)^2/8}.
\end{equation}
In particular each $F^\vee$ is modular of weight zero on a
finite-index subgroup and meromorphic at the cusps.
\end{thm}

\subsection*{Two summation formulas}
Set $1/(q)_j=0$ for $j<0$. For the next few summation formulas the local letter $r$ denotes a
Bailey parameter, independently of the matrix rank. For $r\ge0$ integral put
\[
 D_r(n,m)=\frac{1}{(q)_{n-m}(q)_{n+m+r}},
 \qquad \beta_n=\sum_{m\ge0}D_r(n,m)\alpha_m .
\]
For $r=0,1$ we also use the sum over all $m\in\Z$.
Both sums are finite for fixed $n$. In either convention the following
forms of the Bailey lemma hold for the bounded sequences used here.
\begin{align}
 \sum_{h=0}^n\frac{q^{h(h+r)}\beta_h}{(q)_{n-h}}
 &=\sum_m D_r(n,m)q^{m(m+r)}\alpha_m,\label{invfirst}\\
 \sum_{n\ge0}w_n(-q^s)_n\beta_n
 &=\frac{(-q^t)_\infty}{J}\sum_m
 w_m\frac{(-q^s)_m}{(-q^t)_m}\alpha_m,
 \qquad w_n=q^{\binom n2+tn},\quad s+t=1+r.
 \label{invsecond}
\end{align}
In \eqref{invsecond} we take $s,t>0$ and use the bilateral version
only when $s=t$, in which case the ratio is interpreted as one.
Indeed $D_r(n,m)=D_r(n,-m-r)$ and for $r=0,1$ each index satisfies
$m\ge0$ or $m\le-r$, with both weights invariant under this reflection
in the bilateral cases. Thus the ordinary formulas imply the bilateral
ones by pairing columns, counting a fixed point once.

Here is a short verification. Write
$G(N,k)=(q)_N/((q)_k(q)_{N-k})$ for the Gaussian coefficient.
Comparing coefficients of $\alpha_m$ for $m\ge0$ in
\eqref{invfirst} reduces it, with $N=n-m$ and $x=q^{2m+r}$, to
\[
 \sum_{j=0}^N G(N,j)x^jq^{j^2}(xq^{j+1})_{N-j}=1 .
\]
By the finite $q$-binomial formula the coefficient of $x^l$ on the
left is $G(N,l)(-1)^l q^{\binom{l+1}2}(1)_l$, as required.
For \eqref{invsecond} use
\[
 \sum_{j\ge0}\frac{q^{\binom j2}(-x)^j(b)_j}{(q)_j(bx)_j}
 =\frac{(x)_\infty}{(bx)_\infty}
\]
with $j=n-m$, $b=-q^{s+m}$ and $x=-q^{t+m}$. To see this identity,
multiply by $(bx)_\infty$ and expand $(bxq^j)_\infty$ by Euler's
formula. The coefficient of $x^l$ agrees with that of $(x)_\infty$
since $\sum_j G(l,j)b^{l-j}(b)_j=1$, by induction using
$G(l+1,j)=q^jG(l,j)+G(l,j-1)$.

\subsection*{The initial identity}
The initial Bailey pairs in the two progressions are classical.
In the convention of \cite[Table 1]{kr}, the two values of $e$
below correspond to rows 1 and 2, and the inverted construction
to rows 3 and 4. For $e=1$ one accounts for
$(q^2;q)_{h+h}=(q)_{2h+1}/(1-q)$. We verify the identities directly
to keep track of both parities.

Put $f(j)=\chi(1-j)q^{j(2j-1)/3}$. The two reflections
\[
 f(-1-j)=-q^{2j+1}f(j),\qquad f(2-j)=-q^{2-2j}f(j)
\]
follow from the character. For $h\ge0$ and $e=0,1$ put
$P_{h,e}=\sum_{j\in\Z} f(j)G(2h+e,h+j)$. Then
$P_{h,0}=P_{h-1,1}$ for $h\ge1$ and $P_{h,1}=P_{h,0}$.
In fact, apply successively
\[
 G(N,K)=q^K G(N-1,K)+G(N-1,K-1)
       =G(N-1,K)+q^{N-K}G(N-1,K-1).
\]
The two recurrences follow by cancelling the terms proportional to
\[
 \sum_j f(j)q^jG(2h-1,h+j),\qquad
 \sum_j f(j)q^{-j}G(2h,h+j-1)
\]
respectively. These sums vanish by the two reflections.
Since $P_{0,0}=1$, every $P_{h,e}$ equals one.

Fix $e$, write $\sigma=(-1)^e$ and $r=e+1$. By the symmetry of
the Gaussian coefficient for $e=0$ and the substitution $j=-m$
for $e=1$, the result just proved reads
\begin{equation}\label{invseed}
 \frac1{(q)_{2h+e}}=\sum_{m\in\Z} D_e(h,m) f(\sigma m)
 =\sum_{m\ge0} D_{e+1}(h,m)(1-q^{2m+e+1}) f(\sigma m).
\end{equation}
The second equality follows by the identity
\begin{equation}\label{invchange}
 (1-q^{2m+r})D_r(h,m)=D_{r-1}(h,m)-q^{2m+r}D_{r-1}(h,m+1)
\end{equation}
and $f(\sigma(-m-r))=-q^{2m+r}f(\sigma m)$.
The second column on the right of \eqref{invchange} is
$D_{r-1}(h,-m-r)$. If $r=2$, the missing index $-1$ contributes zero
because $f(1)=0$. The same argument works after multiplying
$f(\sigma m)$ by any function invariant under $m\mapsto-m-r$.

\subsection*{Evaluation}
Split $a=2h+e$ and set $n_i=h+b_1+\cdots+b_i$, so $n_0=h$.
Write
\[
 R=e+\mathbf1_{k=d+1},\quad s=(1+e+\delta)/2,\quad t=1+R-s,
 \qquad E_e=e\big((d+1)/4+k/2\big).
\]
Euler summation over $c$ gives
\[
 (-q^{1-s-n_d})_\infty=
 (-q^{1-s})_\infty(-q^s)_{n_d}q^{-\binom{n_d}2-sn_d}.
\]
Since $T_i=n_i+e/2$, the parity-$e$ contribution to
$q^{-C^\vee}F^\vee$ is
\begin{equation}\label{invnested}
 q^{E_e}(-q^{1-s})_\infty
 \sum_{0\le n_0\le\cdots\le n_d}
 \frac{w_{n_d}(-q^s)_{n_d}}{(q)_{2n_0+e}}
 \prod_{i=0}^{d-1}
 \frac{q^{n_i(n_i+e+\mathbf1_{i<k})}}{(q)_{n_{i+1}-n_i}} .
\end{equation}

Suppose first $k\le d$. Starting with the last expression in
\eqref{invseed}, apply \eqref{invfirst} $k$ times with $r=e+1$.
This multiplies the column coefficient by $q^{km(m+e+1)}$, invariant
under $m\mapsto-m-e-1$. By \eqref{invchange} we may therefore
switch to the bilateral expression with parameter $e$. Apply
\eqref{invfirst} another $d-k$ times with $r=e$, then
\eqref{invsecond} with $s=t=(1+e)/2$. Consequently \eqref{invnested}
is
\begin{equation}\label{invbilateral}
 \frac{q^{E_e}(-q^{1-s})_\infty(-q^s)_\infty}{J}
 \sum_{m\in\Z} q^{B(m)} f(\sigma m),\qquad
 B(m)=(d+1/2)m(m+e)+(k-\delta/2)m .
\end{equation}

If $k=d+1$, use $r=R=e+1$ in all $d$ applications of
\eqref{invfirst} and in \eqref{invsecond}. Put $u=t-s=1-\delta$.
On extracting $(-q^s)_\infty$ instead of $(-q^t)_\infty$, the
factor remaining from the products and the initial coefficient is
\[
 \frac{(-q^{t+m})_\infty}{(-q^{s+m})_\infty}
 (1-q^{2m+r})=1-q^{(2-u)(m+r/2)} .
\]
For $u=1$ this uses $s=r/2$. The exponent from the transformations
is $(d+1/2)m(m+r)+um/2=B(m)$. The identity
\[
 q^{B(-m-r)} f(\sigma(-m-r))
 =-q^{B(m)+(2-u)(m+r/2)} f(\sigma m)
\]
again gives exactly \eqref{invbilateral}.

Finally use Jacobi's triple product
\[
 J(-q^s)_\infty(-q^{1-s})_\infty
 =\sum_{v\in\Z}q^{v^2/2+(s-1/2)v}.
\]
In the exponent of $m$ the quadratic coefficient is $p/6$ and the
linear coefficient is $L_e/6$. Since
$C^\vee+1/12+E_e=L_e^2/(24p)+H_e^2/8$, completing the two squares
proves \eqref{invthetaeq}. The initial sums converge absolutely by
positive definiteness, and the transformed sums by Gaussian decay,
so all the rearrangements are valid.

Splitting $m$ modulo three in \eqref{invthetaeq} gives residue
classes modulo $6p$ in the first square and modulo two in the second.
Refining to moduli $12p$ and four, respectively, gives products of
unary theta series of weight $1/2$. Their transformation laws and
that of $\eta$ give weight zero on a common finite-index subgroup
after division by $\eta^2$, with meromorphic behavior at the cusps.
This proves Theorem~\ref{invtheta}.\hfill$\square$

\subsection*{The inverse shifts in the second progression}
Put $p_-=6d+5$ and $A_-^{-1}=A^{-1}+e_a e_a^t/2$. For the same
indices $k,\delta$ as in Theorem~\ref{invtheta} define
\[
 \widehat B^\vee_{k,\delta}=B^\vee_{k,\delta}-e_a/2,\qquad
 \widehat L_e=p_-e+6k-4-3\delta,\qquad
 \widehat C^\vee=\frac{\widehat L_0^2}{24p_-}+\frac{H_0^2}{8}-\frac1{12}.
\]
These shifts correspond exactly to the second signed list.
Indeed $v=e_a-e_{b_1}/2$ satisfies $A e_a=2v$, so
$A_-=A-vv^t$ by multiplication. With $w=A B^\vee_{k,\delta}$
we get $A_-\widehat B^\vee_{k,\delta}=w-(w_a+1)v/2$.
Thus $(k,\delta)=(0,0)$ gives $-e_a/2+e_{b_1}/4$ and $(1,0)$
gives zero. For $2\le k\le d$ the result is
$(e_{b_1}-e_{b_k})/2$. The final two indices $(d+1,0),(d+1,1)$
give $e_{b_1}/2+e_{b_d}/2+e_c$ and $e_{b_1}/2$ respectively.

\begin{thm}\label{invminusthm}
The $d+3$ normalized sums
\[
 F_-^\vee=q^{\widehat C^\vee}\sum_{a,b_1,\ldots,b_d,c\ge0}
 \frac{q^{Q^\vee+a^2/4-a/2+\sum_{i<k}T_i-\delta c/2}}
      {(q)_a(q)_c\prod_{j=1}^d(q)_{b_j}}
\]
satisfy
\begin{equation}\label{invminus}
 \eta(\tau)^2 F_-^\vee=
 \sum_{e=0}^1\sum_{m,v\in\Z}
 \chi(1-(-1)^e m)\,
 q^{(2p_-m+\widehat L_e)^2/(24p_-)+(2v+H_e)^2/8}.
\end{equation}
In particular all these sums are modular of weight zero.
\end{thm}
\begin{proof}
Replace $q$ by $q^{-1}$ in the equality of the first and last
expressions of \eqref{invseed}, a finite identity. Write $r=e+1$
and $\sigma=(-1)^e$. Using
$(q^{-1};q^{-1})_n=(-1)^n q^{-n(n+1)/2}(q)_n$ gives
\begin{align*}
 \frac{q^{h(h+e)-h}}{(q)_{2h+e}}
 &=\sum_{m\ge0}D_r(h,m)(1-q^{2m+r})\widehat f_e(m),\\
 \widehat f_e(m)&=\chi(1-\sigma m)\,
 q^{m(m+e-1)-\sigma m(2\sigma m-1)/3}.
\end{align*}
In this calculation the two reciprocal factorials in $D_r$ contribute
the exponent $h(h+r+1)+m(m+r)+r(r+1)/2$. The numerator
$1-q^{-2m-r}$ subtracts $2m+r$ from this exponent and reverses
the sign. Direct substitution gives
$\widehat f_e(-m-r)=-q^{2m+r}\widehat f_e(m)$, and if $r=2$ then
$\widehat f_e(-1)=0$. Thus the change of parameter in
\eqref{invchange} and the final reflection work exactly as before.

Since $a^2/4-a/2=h(h+e)-h-e/4$, use the new initial identity in
\eqref{invnested} and replace $E_e$ by $E_e-e/4$. The same
summation steps yield \eqref{invbilateral} with these substitutions
and $\widehat f_e(m)$ in place of $f(\sigma m)$. The new exponent
of the $m$ term is
\[
 B(m)+m(m+e-1)-\sigma m(2\sigma m-1)/3
 =\frac{p_-}{6}m^2+\frac{\widehat L_e}{6}m .
\]
The constant satisfies
$\widehat C^\vee+1/12+E_e-e/4=\widehat L_e^2/(24p_-)+H_e^2/8$.
Completing the squares gives \eqref{invminus}, and the same residue
class argument proves modularity.
\end{proof}

\section{The two parity contributions}\label{characters}
The variable $a$ in the inverse sum has a useful interpretation.
In the notation of the previous section set
\[
 s=2d+3-2k+\delta,\qquad l=1+e,\qquad
 h\in\{0,1\},\quad h\equiv e+\delta\pmod2 .
\]
Then $L_e=lp-3s$ for either sign, with the hat understood for the
minus case. Use the normalized superconformal character series of
Deka and Schilling \cite[(3.2)--(3.3)]{ds},
\[
 \widetilde\chi^{(3,p)}_{l,s}(q)
 =\frac{(-q^{(1+h)/2})_\infty}{J}
 \sum_{j\in\Z}\left(
 q^{j(3pj+lp-3s)/2}-q^{(3j-l)(pj-s)/2}\right).
\]
Here $h$ has the parity of $l-s$. In the first theta factor in
\eqref{invthetaeq} and \eqref{invminus} the two contributing classes
are $m=3j$ and $m=3j-l$, with coefficients $+1$ and $-1$.
The other theta factor is, by the triple product,
\[
 \sum_{v\in\Z}q^{(2v+h)^2/8}
 =2^h q^{h^2/8}J(-q^{(1+h)/2})_\infty^2 .
\]
Consequently the entire contribution of $a\equiv e\bmod2$ to the
normalized inverse sum is
\begin{equation}\label{character}
 2^h q^{(lp-3s)^2/(24p)+h^2/8-1/12}
 (-q^{(1+h)/2})_\infty\,\widetilde\chi^{(3,p)}_{l,s}(q).
\end{equation}

\subsection*{The earlier half-indices}
For $k=d+1$ and $\delta=0$ we have $s=1$. Taking $e=0$ makes
$l=1$ and $h=0$. Put $m=(c,b_d,\ldots,b_1,a/2)^t$. By
\eqref{bgmat} the unnormalized part with even $a$ is
\[
 \sum_{m\ge0}
 \frac{q^{m^tK_\pm m/2+W_\pm^tm}}
 {(q)_{m_1}\cdots(q)_{m_{r-1}}(q)_{2m_r}},
 \quad W_+=(0,1,\ldots,r-1)^t,\quad W_-=W_+-e_r .
\]
These are precisely the left sides in Baek and Gang
\cite[(2.103), (2.112)]{bg}. The matrices in their
(2.96) and (2.105) agree off the last diagonal entry, which is
$2(r-1)$ and $2r$ respectively. Formula \eqref{character} gives
the character evaluation directly. We read the plus model as $SM(3,6r-5)$, following their
Section 2.3 heading and (2.95). The right side of their (2.103)
prints $5r-7$ instead, inconsistent with the preceding text.
For both signs the exponent of the normalizing factor here is
$(p-3)^2/(24p)-1/12$.
The unrestricted sum adds the $e=1$ sector. Neither the matrix
relation nor the even vacuum sector is claimed here as a discovery.

\subsection*{One fewer summation variable}
At the level of summands, take $c=0$, set $g=d+1$, $M=a$,
$N_j=b_1+\cdots+b_{d+1-j}$ for $1\le j\le g-1$, and write
$s'=g+1-k$. Apart from the normalization, the exponent becomes
\[
 \sum_{j=1}^{g-1} N_j(N_j+M)+\sum_{j=s'}^{g-1}N_j+
 \begin{cases}
 \frac g4 M^2+\frac{g-s'+1}{2}M &(+),\\
 \frac{g+1}4 M^2+\frac{g-s'}2 M &(-).
 \end{cases}
\]
The denominators are $(q)_M\prod_{j=1}^{g-1}(q)_{N_j-N_{j+1}}$
with $N_g=0$. These are \cite[(14), (12)]{fw}, respectively.
Restoring $c$ adds the denominator $(q)_c$ and the term
$c^2/2-c(N_1+M/2)-\delta c/2$. The added variable couples to two
parts of the original data.

Writing $p_0=3g+2$ for the plus sign and $p_0=3g+1$ for the
minus sign, the change in order is $p=2p_0-3$.

\section{Which shifts are modular?}\label{rational}
The problem of finding shifts for a prescribed matrix has been studied,
for example, in \cite{kn,kan}. We first isolate the necessary condition,
then prove a criterion using interpolation at affinely independent
shifts. Put $f_A(B)=[\eps]\log F_{A,B,0}(e^{-\eps})$.

\begin{thm}\label{exactshifts}
For $3\le r\le12$, either sign, and every $B\in\Q^r$,
\[
 \boxed{\quad f_{A_\pm}(B)\in\Q\iff B\in\V_\pm,\qquad
 f_{A_\pm^{-1}}(B)\in\Q\iff B\in A_\pm^{-1}\V_\pm .\quad}
\]
Every modular triple on these matrices has $C=f_A(B)$.
\end{thm}
\subsection*{The first coefficient and its inverse}
The normalization in the next lemma agrees with the classical
dual parameters recorded in \cite[Section 3B(f)]{zag}. We give
a calculation for the first coefficient. It applies even when the
sum is nonmodular. Modularity need not pass to the dual triple
in general \cite{wan}.

Let $x\in(0,1)^r$ solve $1-x_i=\prod_jx_j^{A_{ij}}$ and set
\[
 t_i=\frac{x_i}{1-x_i},\quad X=\diag(t_i),\quad G=(A+X)^{-1},
 \quad P_i=t_i(1+t_i),\quad v_i=\frac{t_i-P_iG_{ii}}2 .
\]
By the expansion and modularity condition in
\cite[Theorem 2.3 and Corollary 3.2]{vz}, modularity requires $C=f_A(B)$,
where
\begin{align}
 f_A(B)&=-\frac r{24}+\frac12(B+v)^tG(B+v)
 +\sum_i\left(-\frac{t_i}{12}+\frac{P_iG_{ii}}4
 -\frac{P_i(1+2t_i)G_{ii}^2}{8}\right)\notag\\
 &\hspace{3em}+\frac1{12}\sum_{i,j}P_iP_jG_{ij}^3 . \label{coeff}
\end{align}
For clarity, let $Z$ be a centered Gaussian with covariance $G$.
The mean to compute, apart from $-r/24-\sum_i t_i/12$, is
\[
 \mathbb E\left[
 \sum_i\left(\frac{P_i Z_i^2}4-
       \frac{P_i(1+2t_i)Z_i^4}{24}\right)
 +\frac12\left(\sum_i(B_i+t_i/2) Z_i-\frac16\sum_iP_i Z_i^3\right)^2
 \right].
\]
Writing $Z_i^3=3G_{ii}Z_i+(Z_i^3-3G_{ii}Z_i)$ gives \eqref{coeff},
since the parenthesized remainders are orthogonal to every linear form
and have pairwise moments $6G_{ij}^3$.

\begin{lem}\label{dual}
For any such $A$ in any rank,
\[
 f_{A^{-1}}(A^{-1}B)=\tfrac12 B^t A^{-1}B-\tfrac r{24}-f_A(B).
\]
\end{lem}
\begin{proof}
The inverse point is $1-x$. With primes denoting its data,
$X'=X^{-1}$ and
\[
 G'=A-AGA=X-XGX=AGX,\qquad v'=-X^{-1}v.
\]
Consequently $A^{-1}G'A^{-1}=A^{-1}-G$ and
$A^{-1}G'v'=-Gv$. This proves the claim in positive degrees in $B$.
For the constants the off-diagonal cubic terms cancel since
$P_i'=P_i/t_i^3$ and $G'_{ij}=-t_it_jG_{ij}$ for $i\ne j$.
Also $v^tGv+(v')^tG'v'=v^tX^{-1}v$.
With $P=t(1+t)$ put
\[
 h(t,g)=-t/12+Pg/4-P(1+2t)g^2/8+P^2g^3/12 .
\]
Expansion gives
$h(t,g)+h(t^{-1},t-t^2g)+(t-Pg)^2/(8t)=1/24$.
Summing this identity and including both copies of $-r/24$ proves the
constant term as well.
\end{proof}
Thus the inverse requires no further elimination.
The lemma concerns the first coefficient only and assumes no duality
principle for modularity.
\subsection*{Interpolation at known shifts}
Let $V_0,\ldots,V_r$ be affinely independent rational shifts at which
$f_A$ is rational. Write $B=\sum_i\la_i V_i$ with $\sum_i\la_i=1$.
The $\la_i$ are rational whenever $B$ is rational. A direct expansion
of the quadratic gives
\begin{equation}\label{interp}
 2\left(\sum_i\la_i f_A(V_i)-f_A(B)\right)
 =\sum_{i<j}\la_i\la_j h_{ij},\qquad
 h_{ij}=(V_i-V_j)^t G(V_i-V_j).
\end{equation}
Choose a basis $1,\omega_1,\ldots,\omega_{m-1}$ of the point field.
For $1\le k<m$, let $Q_k$ be the coefficient of $\omega_k$ on the
right side. Each $Q_k$ is a rational linear combination of the
monomials $\la_i\la_j$ with distinct indices.

\begin{lem}\label{span}
For $D\ge2$ form the coefficient matrix of all products $uQ_k$ with
$u$ a monomial of degree $D-2$, omitting the pure powers $\la_i^D$.
If its rank over $\Q$ is $\binom{r+D}{D}-(r+1)$, then the $V_i$ are
exactly the rational shifts with $f_A(B)\in\Q$.
\end{lem}
\begin{proof}
Rationality in \eqref{interp} forces every $Q_k$ to vanish.
The rank hypothesis puts every mixed monomial of degree $D$ in the
span, including $\la_i^{D-1}\la_j$ for all $i\ne j$. Thus at most
one coordinate is nonzero, and that coordinate must be one.
\end{proof}

\subsection*{The modulus-eleven calculation by hand}
For $r=3$ and $A=A_-$, use the following order.
\[
\begin{array}{c|cccc}
 i&0&1&2&3\\\midrule
 V_i&0&-a/2+b_1/4&b_1/2&b_1+c\\
 f_A(V_i)&-5/88&1/44&-1/88&19/88
\end{array}
\]
Set $z=2\cos(\pi/11)$, so $z^5-z^4-4z^3+3z^2+3z-1=0$.
Substitution of the point in Theorem~\ref{main} into $G$ gives the
coefficients of $z,z^2,z^3,z^4$ in $11h_{ij}$, with columns
$01,02,03,12,13,23$, as
\[
 \begin{pmatrix}
 10&22&1&40&13&15\\
 -5&-52&-15&-73&-18&-39\\
 -10&-9&-1&-23&-13&-6\\
 5&13&4&22&9&9
 \end{pmatrix}.
\]
Write $w_{ij}=\la_i\la_j$, $u=w_{13}$, $v=w_{23}$. Row reduction gives
$110w_{01}=-61u+174v$, $22w_{02}=17u+24v$,
$11w_{03}=-9u-3v$, $22w_{12}=-13u-30v$.
Since $w_{01}w_{23}=w_{02}w_{13}$, we obtain
\[
 85u^2+181uv-174v^2=0.
\]
Its discriminant $91921$ lies strictly between $303^2$ and $304^2$.
Thus $u=v=0$ over $\Q$, and all six products vanish. This proves
completeness for the four shifts of the order-eleven matrix.
\subsection*{Exact finite calculation}
Put $p=p_\pm$, $z=2\cos(\pi/p)$ and
$S_j=\sin(j\pi/p)/\sin(\pi/p)$, so $S_0=0$, $S_1=1$ and
$S_{j+1}=zS_j-S_{j-1}$. For the two signs the point is
\[
 x_a^+=\frac z{S_{2d+3}},\qquad
 x_a^-=\frac z{z+S_{2d+1}},\qquad
 x_{b_i}=\frac{z^2}{S_{2d+3-2i}^2},\qquad x_c=1-z^{-2}.
\]
These coordinates lie in $(0,1)$ by monotonicity of sine up to
$\pi/2$ for the indices used in each sign.
The field is $\Q(z)$ since $z^2=(1-x_c)^{-1}$ and
$\Q(z^2)=\Q(z)$ for odd $p$.
Put $m=\varphi(p)/2$. The minimal polynomial $g$ is determined by
$u^mg(u+u^{-1})=\Phi_{2p}(u)$.

For each row below, work in $\Q[z]/(g)$, raise the point equations
to the fourth power to clear denominators, and verify them exactly.
Evaluate \eqref{coeff} at all listed vertices and check that each
nonconstant coefficient vanishes. Form the columns $16h_{ij}$ in the
power basis, drop the constant row, and reduce modulo $\ell$. Take a
row basis, then apply Lemma~\ref{span} in degree $D$. All denominators
used in reduction are units. The ranks in the last column of each block
equal the number of mixed monomials, so the same ranks hold over $\Q$.
The exact checks and Lemma~\ref{dual} finish Theorem~\ref{exactshifts}.\hfill$\square$

\begin{center}\small
\begin{tabular}{r@{\qquad}rrrrr@{\qquad}rrrrr}
\toprule
 &\multicolumn{5}{c}{$A_-$}&\multicolumn{5}{c}{$A_+$}\\
\cmidrule(lr){2-6}\cmidrule(lr){7-11}
 $r$&$p$&$m$&$\ell$&$D$&rank&$p$&$m$&$\ell$&$D$&rank\\\midrule
3&11&5&23&3&16&13&6&53&3&16\\
4&17&8&103&3&30&19&9&191&3&30\\
5&23&11&47&3&50&25&10&101&3&50\\
6&29&14&59&3&77&31&15&311&3&77\\
7&35&12&71&4&322&37&18&149&3&112\\
8&41&20&83&3&156&43&21&173&3&156\\
9&47&23&283&3&210&49&21&197&4&705\\
10&53&26&107&3&275&55&20&331&4&990\\
11&59&29&709&4&1353&61&30&367&4&1353\\
12&65&24&131&4&1807&67&33&269&4&1807\\
\bottomrule
\end{tabular}
\end{center}
At $r=11$ even the larger field gives only $29\cdot12=348$ cubic
rows for $352$ columns, which is why $D$ must be raised there. No
higher radial coefficient is needed.

\paragraph{Conclusion of the proof of Theorem~\ref{classification}.}
Theorem~\ref{signedthm}
establishes existence for both tridiagonal matrices and
Theorems~\ref{invtheta} and~\ref{invminusthm} do so for their inverses.
Theorem~\ref{exactshifts} excludes every further rational shift in
the stated range. The normalization is unique by \eqref{coeff}.
Counting each specified matrix separately gives
$4\sum_{r=3}^{12}(r+1)=340$ matrix--shift pairs.

\paragraph{Limits of the rank calculation.}
If $m-1<r$, the $m-1$ nonconstant quadrics, restricted to
$\sum\lambda_i=1$, cannot cut out a nonempty finite complex locus
by the dimension theorem. Thus Lemma~\ref{span} cannot prove
completeness for these orders, regardless of $D$. This occurs for
infinitely many $p$ in the two progressions taken together. Indeed
one can take products of successive primes starting at five, since
$\varphi(p)/p$ then tends to zero. This argument leaves the rational
points open. For prime $p$ the dimension count leaves no obstruction,
since $m-1=(p-3)/2$ exceeds $r$, and the table shows that degree
three suffices at every prime order up to $53$ and degree four at
$59$ and $61$. A uniform proof of shift completeness should
therefore begin with prime orders.

\section{The sine coefficient and the field of a factor}
The leading coefficient at the cusp zero also constrains other representations. For either progression let $p=p_\pm$,
$A=A_\pm$, and index the shifts by the inverse parameters $k,\delta$
of the previous section. Put
\[
 s=2d+3-2k+\delta .
\]
Thus the sine indices are $1,2,3,5,\ldots,2d+3$. For the zero shift
$s=2d+3$ in the plus case and $2d+1$ in the minus case.
Both are relatively prime to the respective $p$.

\begin{prop}\label{growth}
For the paired signed and inverse sums at $q=e^{-\varepsilon}$, the
positive leading coefficients in front of the exponential terms are
\[
 \beta^\vee=\frac4{\sqrt p}\sin\frac{s\pi}{p},\qquad
 \beta=\frac{\beta^\vee}{\sqrt{\det A}},\qquad
 \det A_+=2^{2-d},\quad\det A_-=2^{1-d}.
\]
Their exponents, in units of $L(1)/\varepsilon$, are respectively
$2-4/p$ and $d+4/p$.
\end{prop}
\begin{proof}
In the inverse formulas write $L_e=pe+p-3s$ for either sign, dropping
the hat for the minus case. The first square in the exponent becomes
$(p/6)(m+w_e)^2$ with $w_e=L_e/(2p)$. The character equals
$(2/\sqrt3)\sin(2\pi(1-(-1)^em)/3)$. Poisson summation in $m$
has least absolute frequency $1/3$ in the two exponentials of the
sine. Thus its leading term is
\[
 \frac2{\sqrt3}\sqrt{\frac{6\pi}{p\varepsilon}}\,
 e^{-2\pi^2/(3p\varepsilon)}
 \sin\left(\frac{2\pi}{3}(1+(-1)^e w_e)\right).
\]
For either parity the sine is $\sin(s\pi/p)$. The second square
contributes $\sqrt{2\pi/\varepsilon}$, and
$\eta^2\sim(2\pi/\varepsilon)\exp(-\pi^2/(3\varepsilon))$.
Adding the two parities proves the inverse formula.

Write $X=\diag(x_i)$ and $x^B=\prod_i x_i^{B_i}$. The ordinary
saddle formula \cite[Theorem 2.3]{vz} gives
$\beta=x^B/\sqrt{\det(A(I-X)+X)}$. For the inverse point $\mathbf1-x$
and shift $A^{-1}B$ the numerator stays the same by \eqref{saddle}.
The determinant is divided by $\det A$. The values of $\det A$
follow from \eqref{forms}, since the change to the linear forms
inside the squares has determinant of absolute value two.
The exponents also follow independently from Theorem~\ref{main}.
\end{proof}

\begin{prop}\label{field}
If $(s,p)=1$, every single ordinary Nahm representation of the same
function with rational data has a positive point field containing
$E=\Q(\zeta_p)^+$. If $p$ is a prime power, the same containment
holds for at least one factor in every finite product of such sums.
\end{prop}
\begin{proof}
We give the argument for either coefficient $\gamma=\beta,\beta^\vee$.
Its square is a positive rational multiple of
$u_s=2-\zeta_p^s-\zeta_p^{-s}$. For $(s,p)=1$ the conjugates of
$u_s$ are positive and distinct. Thus $\Q(\gamma^{2m})=E$ for
every positive integer $m$. By the saddle formula, some positive
even power of the coefficient of any rational Nahm sum belongs to its
point field, proving the first claim.

For a product, let $\gamma_i$ and $K_i$ be the corresponding coefficients
and fields. Take an even $N$ with $\gamma_i^N\in K_i$ for every $i$.
In a finite Galois extension $P/\Q$ containing all the fields, take
norms of $\gamma^N=\prod_i\gamma_i^N$ to $E$ to get
\[
 \gamma^{N[P:E]}=\prod_i N_{P/E}(\gamma_i^N),\qquad
 N_{P/E}(\gamma_i^N)\in K_i\cap E .
\]
Indeed $\operatorname{Gal}(P/E)$ is normal, so every automorphism
fixing $K_i$ permutes the factors of this norm.

Suppose $p$ is an odd prime power. Write
$\operatorname{Gal}(E/\Q)=\langle\sigma\rangle$ of order $m$.
In the integral group ring form
\[
 \Delta=\prod_{\ell\mid m,\ \ell\ {\rm prime}}
 (1-\sigma^{m/\ell}).
\]
It is nonzero by evaluation at a primitive $m$th root of unity and has
augmentation zero. Acting multiplicatively, it sends every element
of every proper subfield's multiplicative group to $1$. On the other
hand, it cannot send $u_s$ to $1$. The conjugates of $u_s$ are the
squares of $2\sin(j\pi/p)$ for $1\le j<p/2$ prime to $p$, and
their ratios to the $j=1$ term are multiplicatively independent
for $j>1$ by the prime-power circular unit theorem
\cite[Lemma 8.1 and Theorem 8.2]{wash}. This contradicts the norm
identity if every $K_i\cap E$ is proper.
\end{proof}

Thus a prime $p=6r-5$ forces degree at least $3r-3$ on the point
of any single ordinary representation of the zero-shift function,
attained by the given point, and the other progression forces
$3r-4$ at primes $p=6r-7$. These are lower bounds on any uniform
degree bound in the indicated ranks. They say nothing about the
number of variables of an alternative representation.

\begin{prop}
For prime-power $p$ each of the two orientations in its progression
has multiplicatively independent coordinates.
\end{prop}
\begin{proof}
Let $p=\ell^a$ and $t_j=2\sin(j\pi/p)$ for $1\le j<p/2$. The $t_j$
with $\ell\nmid j$ are multiplicatively independent. Indeed their
squares all have norm $\ell$ in $E$, so the sum of the exponents in
a relation vanishes, and the same circular unit theorem applies.

We claim independence for the set of indices
$\mathcal I=\{1,2,3,5,\ldots,2d+3\}$ as well. For a nonprimitive
index $\ell j$ use the distribution identity
\[
 t_{\ell j}=\prod_{u=0}^{\ell-1} t_{[j+up/\ell]},
\]
where brackets reduce modulo $p$ up to sign into $(0,p/2)$.
This follows by taking absolute values in the factorization of
$1-\zeta_p^{\ell j}$. Every factor index has $\ell$-adic valuation
one less and determines the index on the left uniquely by multiplication
by $\ell$ and folding. The entries on the right are distinct. There is
always an even index at least four among them. In fact choose $u=1$
for $j$ odd and $u=2$ for $j$ even, using $\ell\ge5$ and
$j<p/(2\ell)$.

In any nonzero relation on $\mathcal I$, choose an index of maximal
$\ell$-adic valuation with nonzero exponent. At each expansion follow
an even index at least four down to a primitive factor. None of these
intermediate or final indices belongs to $\mathcal I$, and the unique
reverse path shows that its final exponent cannot cancel. If the
starting index was already primitive no expansion is needed. This
contradicts primitive independence.

Now $x_c=t_1t_3/t_2^2$ and $x_{b_i}=t_2^2/t_{2d+3-2i}^2$. Only $x_a$
involves $t_{2d+3}$, with exponent $-1$ or $-2$. Only $x_c$ involves
$t_1$. Removing those two leaves the independent middle coordinates.
Invertibility of $A$ gives independence for the complementary point.
\end{proof}

\section*{Author contributions and use of AI tools}
The author posed the problem and directed the work. OpenAI ChatGPT
and Anthropic Claude assisted with the development and checking of
arguments and calculations, with the numerical verification of the
identities, and with the preparation and revision of the manuscript.
The author takes responsibility for the mathematical claims.

\end{document}